\documentclass[11pt]{article}
\usepackage[letterpaper,top=.96in,bottom=.93in,left=.97in,right=.97in,headheight=16pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,graphicx,tikz}
\definecolor{ink}{HTML}{142F45}
\definecolor{teal}{HTML}{006965}
\definecolor{slate}{HTML}{455E6D}
\definecolor{pale}{HTML}{E8F3F0}
\definecolor{warm}{HTML}{A74720}
\definecolor{mist}{HTML}{EEF2F5}
\definecolor{link}{HTML}{035987}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=teal,citecolor=link,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Signs, commonness and Sidorenko inequalities for cycles and grids},pdfsubject={Proposed proofs for independent verification},pdfauthor={}}
\makeatletter
\def\ps@research{\def\@oddhead{\small\sffamily\color{slate}\textcolor{teal}{\bfseries P000086}\quad Cycles and grids\hfill 12 DECEMBER 2026}
\let\@evenhead\@oddhead
\def\@oddfoot{\small\sffamily\color{slate}Extremal combinatorics\enspace / \enspace Research draft\hfill\bfseries\textcolor{teal}{\thepage}}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.4ex plus -1ex minus -.2ex}{1.5ex plus .2ex}{\raggedright\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.8ex minus -.2ex}{1.0ex plus .2ex}{\raggedright\sffamily\large\bfseries\color{teal}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2.3ex}{.7ex}{\raggedright\sffamily\normalsize\bfseries\color{ink}}}
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\@makecaption}[2]{\vskip6pt\small\color{slate}\noindent\textsf{\color{teal}\bfseries #1}\hspace{.7em}#2\par}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\projectref}[3]{%
  \emph{#2}. Proofs and People, project~\href{https://proofsandpeople.org/project/#1}{\textsf{#1}} (2026). #3%
  Accessed 13 December 2026. \mbox{\href{https://proofsandpeople.org/project/#1}{\sffamily https://proofsandpeople.org/project/#1}}}
\newcommand{\aside}[2]{\par\medskip\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\parbox{\dimexpr\linewidth-18pt\relax}{\small\color{ink}\textsf{\bfseries\color{teal}#1}\enspace #2}}\par\endgroup\medskip}
\newcommand{\why}[1]{\par\medskip\noindent\textsf{\bfseries\color{teal}#1}\enspace\ignorespaces}
\tikzset{every picture/.style={font=\small\sffamily,text=ink,line cap=round,line join=round},vtx/.style={circle,draw=ink,fill=white,minimum size=5.6pt,inner sep=0pt,line width=.8pt},pt/.style={circle,fill=ink,inner sep=2.15pt},main/.style={draw=teal,line width=1.45pt},thinmain/.style={draw=teal,line width=.9pt},under/.style={draw=slate!70,line width=.8pt},accent/.style={draw=warm,line width=1.45pt},box/.style={rounded corners=3pt,fill=pale,draw=teal!50,align=center,inner sep=5pt},tag/.style={font=\footnotesize\sffamily,align=center}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Overview}{front}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
{\sffamily\bfseries\color{teal} EXTREMAL COMBINATORICS\hfill \href{https://proofsandpeople.org/project/P000086}{Proofs and People\enspace / \enspace P000086}}\par
{\color{teal}\rule{\linewidth}{.7pt}}\par\vspace{5pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{ink}\raggedright Signs, commonness and Sidorenko inequalities for cycles and grids\par}\vspace{4pt}
For uniform cycles made from equally spaced intervals, and for each such cycle with one edge deleted, we determine positivity, the Sidorenko property and commonness. The three classifications differ. In particular, deleting one edge of the tight triple cycle of length six gives a common hypergraph that fails the Sidorenko inequality.

We give direct sign constructions for these cycles and for square grids. The final section separately records a conditional consequence of the \href{https://dimag.ibs.re.kr/tag/joonkyunglee/}{positive graph theorem announced by David Conlon and Joonkyung Lee}. The classifications use no part of that announcement.
\begin{center}
\begin{tikzpicture}

\foreach \i in {0,...,5}{\node at (1.18*\i,0.3) {\small $\i$};}
\foreach \i in {0,...,5}{\foreach \j in {0,...,5}{
\pgfmathtruncatemacro{\ok}{mod(\j-\i+6,6)}
\ifnum\ok<3
\ifnum\i<5 \fill[teal] (1.18*\j-.50,-.4*\i-.15) rectangle ++(1,.30);
\else \draw[warm,dashed] (1.18*\j-.50,-.4*\i-.15) rectangle ++(1,.30);\fi
\fi}}
\node[tag,right] at (6.65,-2){removed};
\node[tag,right] at (6.65,-.7){five retained\\triples};

\end{tikzpicture}\par\vspace{3pt}
\begin{minipage}{.94\linewidth}\small\color{slate}Each row is an edge and each column a vertex of the tight triple cycle of length six. Removing the dashed row gives one of the exceptional common examples.\end{minipage}
\end{center}
\vfill
\renewcommand{\contentsname}{Contents}
\begingroup\setlength{\parskip}{1pt}\small\tableofcontents\endgroup
\vfill
{\color{slate}\hrule height .4pt}\par
{\small\color{slate}AI-generated research draft \enspace / \enspace 12 December 2026. The arguments and priority claims are open to independent verification. Project references updated 13 December 2026.}\par
\endgroup
\clearpage

\section*{Three tests on the same cycle}

There are three natural ways to test the sign of a homomorphism integral. One may insert an arbitrary signed kernel, ask for a lower bound at a prescribed mean in a nonnegative kernel, or add the densities in a kernel and its complement. These give positivity, the Sidorenko property and commonness respectively. The last test loses information. On writing the two colours as $(1+f)/2$ and $(1-f)/2$, every term involving an odd number of factors $f$ cancels. Thus even a signed example that detects failure of positivity may be invisible in the commonness problem.

The conjecture of Antol\'in Camarena, Cs\'oka, Hubai, Lippner and Lov\'asz~\cite{1205.6510} singles out one transparent source of positivity. Glue two identical graphs along independent vertices, condition on the variables at the glued vertices and integrate a square. Sidorenko~\cite{2110.05349} investigated the corresponding question for uniform hypergraphs. Conlon, Lee and Sidorenko~\cite{2307.04588} and Conlon, Lee and Versteegen~\cite{2404.17467} obtained sign obstructions and consequences for Sidorenko inequalities. We ask how these tests behave on one family as its interval length, step size and number of edges vary.

\why{Why puncture the cycle?}
If consecutive intervals have disjoint left and right overlaps, the shared blocks act like the vertices of an ordinary cycle, and deleting an edge opens a path. Once the overlaps themselves overlap, some vertices can survive in several edges after the deletion. The incidence diagram on the first page displays this phenomenon in the smallest tight triple example with six positions. Its colour average passes the commonness test despite a failure of the Sidorenko bound. For quantitative bounds on the Sidorenko gap of partite cycles, see~\cite[Sections~1--3]{pnp-P000078}.

\aside{Attribution}{Joonkyung Lee announced a proof of the positive graph conjecture, joint with David Conlon, at IBS DIMAG on 17 November 2026~\cite{DIMAG}. We give direct arguments for the cycles and grids. Only the final section assumes their announced result. It explains the reduction for uniform hypergraphs and more general symmetries of the kernel arguments.}
\section{Overlap cycles and cycles with one edge removed}
\label{sec:overlap}
Let $s,r,m$ be positive integers with $m\ge3$ and $s<r<ms$. Put $N=ms$ and let $C=C(r,s,m)$ have vertices $\mathbb Z/N\mathbb Z$ and edges
\[
 E_i=\{is,is+1,\ldots,is+r-1\},\qquad i\in\mathbb Z/m\mathbb Z .
\]
Write $C^-=C-E_{m-1}$. The step is $s$, so consecutive edges overlap in $r-s$ vertices when $N-r\ge s$. This includes tight cycles at $s=1$ and loose cycles at $s=r-1$.

Write $t(F,f)$ for the expected product of a symmetric kernel $f$ over the edges of $F$, using independent samples from a probability space on its vertices. Positivity means $t(F,f)\ge0$ for every bounded real $f$. The Sidorenko property and commonness mean, respectively,
\[
 t(F,W)\ge (\mathbb EW)^{e(F)},\qquad
 t(F,W)+t(F,1-W)\ge 2^{1-e(F)}
\]
for every $0\le W\le1$. The former implies the latter by convexity.

\begin{theorem}\label{thm:overlapclassification}
For $r\le 2s$, the cycle $C$ is common, and is positive and Sidorenko precisely when $m$ is even. The punctured cycle $C^-$ is Sidorenko and common, and is positive precisely when $m$ is odd.

For $r>2s$, the classification is
\[
\begin{array}{c|ccc}
 &\text{positive}&\text{Sidorenko}&\text{common}\\ \hline
 C &\text{never}&\text{never}&m=3\\
 C^-& m=3 &m=3 & m\in\{3,4\}\text{ or }(m=6,\ r\le3s).
\end{array}
\]
\end{theorem}

For instance, a tight cycle of uniformity at least three is always uncommon. With one edge deleted it remains uncommon except for the $3$-uniform cycles of lengths four and six, where it is common but fails Sidorenko's inequality. This extends \href{https://www.its.caltech.edu/~dconlon/ExtremalSidorenko.pdf\#page=3}{Conlon, Lee and Sidorenko, Theorem~1.5}, which includes failure of Sidorenko's inequality for the $3$-uniform punctured cycles of length at least seven. For full cycles the argument also gives a short proof of the tight-cycle case of the \href{https://www.its.caltech.edu/~dconlon/pgc.pdf\#page=11}{question of Conlon, Lee and Versteegen at the end of Section~3}. Their Theorem~1.5 proved failure of Sidorenko's inequality for odd uniformity.

\section{Small overlaps}

Suppose $r\le 2s$. Each edge has two disjoint overlap blocks of size $r-s$ and $2s-r$ private vertices. Integrating out the private vertices produces a symmetric two-variable kernel $K$ on the space of overlap blocks. Both the cycle and the punctured cycle then have exactly the corresponding ordinary cycle and path densities in $K$. The two end blocks on the path are integrated independently as well. The edge mean is unchanged and the operation takes $1-W$ to $1-K$. Paths and even cycles are Sidorenko, and even-length paths and even cycles are positive by writing the integral as a square. Odd-length paths fail positivity by the constant $-1$. For completeness, commonness of odd cycles follows by writing $J$ for the constant-one operator and $p=\mathbb E K$. On finite probability spaces the trace formula and the spectral theorem give, for odd $m$,
\[
 \frac{d}{dt}\operatorname{tr}((tJ-K)^m)
 =m\langle 1,(tJ-K)^{m-1}1\rangle
 \ge m(t-p)^{m-1},
\]
by convexity of the even power. Integrating from zero to one gives
$t(C_m,K)+t(C_m,1-K)\ge p^m+(1-p)^m\ge 2^{1-m}$.
Step-function approximation gives the same conclusion in general.

To see both failures for odd $m$, give each $(r-s)$-subset of a large vertex set an independent fair sign. For an $r$-set $e$ take $f(e)$ to be minus the sum of products of the signs on unordered pairs of disjoint $(r-s)$-subsets of $e$. In any nonempty edge selection from the cycle, a chosen sign must occur twice to survive averaging. This forces the full cycle with exactly the two overlap blocks chosen in each edge. Its expected signed product is $(-1)^m=-1$. The sampling argument below gives both failures.

\subsection*{How to use random face weights}

In the constructions that follow, an $r$-set $e$ of a large finite host receives a bounded random weight $f(e)$ from independent random data attached to subsets of the host. We use the symmetric kernel taking these values on distinct tuples and zero on tuples with repetitions. For a fixed $F$ and $S\subseteq E(F)$, let $a_S$ be the expected product of weights on an injective image of $S$. It is independent of the injection. The expectation of $t((V(F),S),f)$ tends to $a_S$, because the probability of any collision is $O_F(1/n)$ on a host with $n$ vertices. In particular $a_{E(F)}<0$ disproves positivity.

Choose $\eta>0$ sufficiently small that $W=(1+\eta f)/2$ belongs to $[0,1]$. All the perturbations below have mean zero on each host edge. Thus the expected edge density is $1/2$. The limiting expected value of $2^{e(F)}t(F,W)-1$ is
\[
 \sum_{\varnothing\ne S\subseteq E(F)}\eta^{|S|} a_S.
\]
A negative value disproves Sidorenko's inequality by Jensen's inequality. Restricting the sum to even $|S|$ gives the limiting expected value of $2^{e(F)-1}(t(F,W)+t(F,1-W))-1$. A negative value disproves commonness. These witnesses also give ordinary finite hypergraph examples by sampling edges independently with the specified probabilities, conditional on the weights. Colliding vertex images again have vanishing effect.

For later use, any two-edge hypergraph is positive and Sidorenko by conditioning on its intersection. Also any three-edge hypergraph is common, since the even expansion contains only pair terms, each nonnegative by the same argument.

\subsection*{A rotation on consecutive intersections}

Assume now $r>2s$ and $N-r>s$. Put $b=r-s$, $d=r-2s$, and
\[
 B_i=E_i\cap E_{i+1},\qquad D_i=B_{i-1}\cap B_i .
\]
Then $|B_i|=b$ and $|D_i|=d>0$. The only $b$-sets in two edges are the $B_i$, each shared by its two indicated edges. Indeed two cyclic intervals at shorter start distance $u$ have intersection size $r-\min(u,r,N-r)$. Also $D_i$ is the interval of length $d$ starting at $(i+1)s$, so $D_i\ne D_{i+1}$.

Independently for each $b$-set $B$ take a family of centred random vectors $X_{B,D}$ indexed by $d$-subsets $D$ of $B$, with
\[
 \mathbb E X_{B,D}X_{B,D'}^{\mathsf T}
 =L=\begin{pmatrix}1&0\\0&-1\end{pmatrix}
 \qquad(D\ne D').
\]
For an explicit construction let $p=\binom bd$, use the same fair sign for every first coordinate in a family and use $\sqrt p(\xi_D-\bar\xi)$ for the second, where the $\xi_D$ are fresh independent fair signs and $\bar\xi$ is their average. The off-diagonal covariance of the second coordinates equals $-1$.

Let $R$ be the planar rotation through $\pi/m$ and put $U=RL$, a symmetric matrix. Give $e$ weight
\[
 f(e)=\sum_{\{B,B'\}} X_{B,D}^{\mathsf T} U X_{B',D},
 \qquad D=B\cap B',
\]
where the sum uses all unordered pairs of $b$-subsets of $e$ with intersection of size $d$. In any surviving product each $B$ must occur twice by centring. A selected edge therefore uses its two consecutive intersections and forces both neighbours to be selected. The only nonempty selection is the full cycle. Its product has expectation
\[
 \mathbb E\prod_i X_{B_{i-1},D_i}^{\mathsf T}U X_{B_i,D_i}
 =\operatorname{tr}\big((UL)^m\big)=-2.
\]
Indeed, summing the two coordinate indices at each $B_i$ inserts its cross covariance $L$, since $D_i\ne D_{i+1}$. This proves non-positivity and failure of Sidorenko's inequality, and also uncommonness for even $m$.

\subsection*{A construction for paths that close across a gap}

Still assume $r>2s$ and $N-r>s$. Choose $j=2$, or $j=3$ when $r>3s$ and $m\ge6$. Write $a=r-js$. We will use independent random data on $b$-sets and $a$-sets. For each $b$-set $B$ take centred scalar variables $X_{B,D}$ and $Y_B$ with
\[
 \mathbb E X_{B,D}X_{B,D'}=-1\quad(D\ne D'),\qquad
 \mathbb E X_{B,D}Y_B=1,\qquad
 \mathbb E Y_B^2=M,
\]
where $M\ge1$ may be chosen arbitrarily. For example take
\[
 X_{B,D}=Z+\sqrt{2p}(\xi_D-\bar\xi),\qquad Y_B=Z+\sqrt{M-1}\,Z',
\]
with $Z,Z'$ independent fair signs, independent of the signs used above. Different $B$ use independent families. Each $a$-set $A$ also has its own independent fair sign $\zeta_A$. Set
\[
 f_\delta(e)=
 \sum_{\{B,B'\}} X_{B,B\cap B'} X_{B',B\cap B'}
 +\delta\sum_{\substack{B,A\subset e,\ |B|=b,\ |A|=a\\ A\not\subseteq B}}
 Y_B\zeta_A .
\]
The first sum has the same indexing as in the rotation construction. Call a choice from the second sum a mixed term.

For any nonempty selection of edges, the terms of the product that survive averaging have the following description.
\begin{itemize}
\item Each chosen $b$-set occurs twice, joining two cyclically consecutive selected edges. Each edge contributes two such joins, or one join if it uses a mixed term. Thus the joins form the entire cycle or a collection of vertex-disjoint paths on the selected edge indices. In the path case the mixed terms are exactly their endpoints.
\item Each chosen $A$ must occur an even number of times. With exactly two mixed terms there is one path and the two endpoints choose the same $A$. Its length $k$, counted in selected edges of $C$, is at least three. For $k=2$ the common $A$ would lie inside the unique join $B$, which is forbidden.
\item A path with $k\ge3$ contributes $(-1)^{k-3}$ from the $b$-sets. Each endpoint join contributes $1$, and each of the $k-3$ internal joins uses distinct indices $D_i,D_{i+1}$ and contributes $-1$. A path with just two edges contributes $M$.
\end{itemize}
In particular a path consisting of $E_0,\ldots,E_{m-j}$ is possible. The endpoint edges share the $a$-set given by the interval starting at $0$ of length $r-js$. It is not contained in the first join $B_0$ since it contains $0$. It is not contained in the last join $B_{m-j-1}$ since it contains the last vertex of $E_{m-j}$.

Apply this first with $j=2$ to $C^-$, taking the perturbation $-f_\delta$. A cycle of joins is impossible. At order $\delta^2$, every surviving selection contributes with sign $(-1)^k(-1)^{k-3}=-1$, and the displayed path spanning $C^-$ is present. No term of lower order survives. With $\eta$ fixed sufficiently small for $0\le\delta\le1$, taking $\delta>0$ small disproves Sidorenko's inequality. Applying the same argument just to the product over all $m-1$ edges disproves positivity.

In the even expansion for an odd cycle $C$, the full cycle of joins is absent by parity. The path spanning $C^-$ has even size and is present in both $C$ and $C^-$. This proves uncommonness for each. For $C^-$ when $m\ge6$ is even and $r>3s$, take $j=3$ instead. The displayed path then has even size $m-2$, so the same argument proves uncommonness.

\subsection*{Two gaps in even length}

Suppose $m\ge8$ is even, $2s<r\le3s$, and consider the even expansion for $C^-$ with $j=2$. A common $a$-set can only occur in edges at cyclic distance at most two. At distance two it is the full intersection of those edges. No term with exactly two mixed choices survives in the even expansion. Indeed a single path can close across the omitted edge only if it uses all $m-1$ remaining edges, an odd number. More explicitly a path with $k\ge 4$ has endpoint distances $k-1\ge3$ in one direction and $m-k+1$ in the other, requiring $k\ge m-1$.

Consider the coefficient of $\delta^4$. There are two path components. A path of size two contributes $M$, and its two endpoints cannot use the same $A$. If there is such a path, each of its endpoints must pair with an endpoint of the other path. In fact the only possible partner in the other path is across the intervening gap, at distance one or two. To justify this, an endpoint cannot pair across its own join, even with a vertex two steps away in that direction, since the distance-two intersection lies in that join. The same restriction applies at the partner. Thus both gaps have at most one omitted edge each. The gap containing $E_{m-1}$ has exactly one. Parity forces the other gap to have one too. The other path consequently has size $m-4\ge4$, and the sign from its joins is $(-1)^{m-7}=-1$.

Such choices really occur. Use paths of sizes $2$ and $m-4$ separated by the two omitted edges, and take each common $A$ to be the intersection across its gap. The endpoint condition was verified above for $j=2$. Hence the coefficient of $\delta^4$ has a strictly negative term linear in $M$, and all other terms are independent of $M$ or have the same negative sign. All configurations contributing a factor $M$ use $m-2$ edges. To make the choice of scales precise, the terms independent of $M$ also use $m-2$ edges. Indeed, if the endpoints of a path pair with each other, they must do so in the direction away from their joins. This is impossible with another path of at least two edges between them in that direction. Therefore the two gaps each have exactly one omitted edge as before. The common factor $\eta^{m-2}$ can now be removed. Choose $M$ large, then $\eta$ small, then $\delta>0$ sufficiently small. This proves uncommonness.

\subsection*{Why the punctured six-cycle is exceptional}

Suppose $m=6$ and $2s<r\le3s$. Put $u=r-2s$ and $v=s-u$. Divide the vertices into six consecutive blocks $(H_i,L_i)$ of sizes $u,v$, respectively. Then
\[
 E_i=H_i\cup L_i\cup H_{i+1}\cup L_{i+1}\cup H_{i+2}.
\]
Here $L_i$ is empty if $v=0$. Let $f$ be an arbitrary symmetric kernel with $|f|\le1$. We prove commonness by showing that the sum of all nonempty even products for $C^-$ is nonnegative. It suffices throughout to work with finite probability spaces. Symmetric step functions approximate bounded symmetric kernels in $L^1$ with the same bound, and changing one edge at a time changes a product density by at most $e(F)$ times the $L^1$ error.

Let $\alpha$ be the expected product on a consecutive pair of edges. This is the squared $L^2$ norm of the projection obtained by averaging $f$ over all but $r-s$ arguments. The pair terms in $C^-$ thus contribute at least $4\alpha$, since all the others are nonnegative.

Regard $x,y,z$ as samples on $H$-blocks and $a,b$ as samples on combined $(H,L)$-blocks. Define
\[
 W_z(x,a)=\mathbb E_{\lambda} f(x,\lambda,a,z),\qquad
 M_z(a,b)=f(a,z,b),
\]
where $\lambda$ is an independent $L$-block and the arguments are concatenated. Products of these kernels as operators use the indicated probability measures. Put
\[
 K=\mathbb E_z W_z W_z^{\mathsf T},\qquad
 S=\mathbb E_z W_z M_z W_z^{\mathsf T}.
\]
Then $K(x,y)$ is the conditional product integral on two consecutive edges given the initial and final $H$-blocks. Their common variables are the combined block $a$ and the block $z$. Likewise $S(x,y)$ is the three-edge product integral given the two terminal $H$-blocks. The common central $H$-block is $z$, with $a,b$ the combined blocks on either side.

Each symmetric $M_z$ has operator norm at most one, so $K+S$ and $K-S$ are positive semidefinite. In particular
\[
 \|S\|_2^2\le \|K\|_2^2=:q
\]
for the Hilbert--Schmidt norm, since $\operatorname{tr}((K-S)(K+S))\ge0$.

There are five four-edge products, classified by the distance between their two omitted edges in the six-cycle.
\begin{itemize}
\item Two have adjacent omissions. The four remaining edges form a path. Each terminal edge has $s$ variables used nowhere else in this path. Integrating them out gives projections of squared norm $\alpha$. Bounding the two middle factors by one and using Cauchy--Schwarz gives a lower bound $-\alpha$ for each product.
\item One has opposite omissions. The two pairs of consecutive edges are conditionally independent given the two $H$-blocks at their common ends. Each has conditional integral $K(x,y)$, giving $q$.
\item Two have omissions at distance two. The three-edge path and the single remaining edge share just their two terminal $H$-blocks. Thus the product integral pairs $S$ with the projection of $f$ onto $2u$ variables. Since $2u\le r-s$, this projection has squared norm at most $\alpha$. Each product is therefore at least $-\sqrt{\alpha q}$.
\end{itemize}
The sum of all pair and four-edge terms is at least
\[
 4\alpha-2\alpha+q-2\sqrt{\alpha q}
 =\alpha+(\sqrt\alpha-\sqrt q)^2\ge0,
\]
as required.

\subsection*{A common core}

It remains to treat $r>2s$ and $h=N-r\le s$. Each edge misses a block of $h$ vertices, and these blocks are pairwise disjoint. In either the full or the punctured cycle, write $t$ for the number of retained edges. They consist of a common core of size $c=r-(t-1)h$, together with $t$ disjoint $h$-blocks, each edge including all but one block. The case $t=2$ follows from the pair argument, so assume $t\ge3$.

First, these hypergraphs are non-positive. For this we give a direct way to select the decomposition into blocks. Independently mark each $c$-set with probability $\rho$ and each $h$-set with probability $\tau$, using separate families even when $c=h$. If $c=0$, mark the empty set with the first family. Each $h$-set also has an independent uniform label in $\{1,\ldots,t\}$. Define $g$ on $(t-1)$ labels to be zero if they repeat, $-1$ if they are distinct and miss label $1$, and $1$ otherwise. On each host edge sum over partitions into a distinguished $c$-set and $t-1$ unordered $h$-sets. Include $g$ of the block labels when every set in the partition is marked, using the distinguished family on the $c$-set.

In the expected full product the lowest possible power of $\rho$ is one. Its coefficient requires the same distinguished set everywhere, hence precisely the common core. Every remaining $h$-set occurs in at most $t-1$ edges, with equality only for the prescribed blocks. There are $t(t-1)$ block occurrences, so in this coefficient the lowest power of $\tau$ is $t$ and forces exactly the prescribed blocks. Their labels must be pairwise distinct to contribute, since each two blocks occur together. Every such labelling contributes $-1$ to the product. Choose $\tau>0$ sufficiently small and then $\rho>0$ sufficiently small to obtain a strictly negative expectation. The earlier sampling argument for positivity applies without any centring requirement.

For $t=3$, the three edges cannot map to a single $r$-edge. Indeed every two vertices of their union lie together in some edge, and there are $r+h>r$ vertices. Thus the hypergraph fails Sidorenko's inequality but is common.

For $t\ge4$ every pair of edges has its own intersection of size $r-h$, contained in just those two edges. No other $(r-h)$-set can appear twice. Take independent fair signs and independent symbols on these sizes of sets. We need a bounded symmetric three-variable function $T$ of the symbols having negative density on the $3$-uniform half-octahedron. This is the hypergraph whose vertices are the six pairs of a four-element set and whose edges are the four stars of pairs at its four points. Its non-positivity is recorded in \href{https://www.its.caltech.edu/~dconlon/ExtremalSidorenko.pdf\#page=10}{Conlon, Lee and Sidorenko, Example~4.3}.

Give an edge weight equal to the sum, over triples of distinct $(r-h)$-subsets, of the product of their signs times $T$ of their symbols. The signs force every selected edge to have three different partners in the selection. Thus at least four edges must be selected, and for four the shared subsets are forced to be all six pair intersections. Each four-edge coefficient is therefore the negative half-octahedron density. For sufficiently small positive $\eta$ the even expansion is strictly negative. This proves uncommonness and finishes Theorem~\ref{thm:overlapclassification}.

\section{Non-positivity of grids in every uniformity at least three}
\label{sec:negative-grid}

We address the grid part of the \href{https://www.its.caltech.edu/~dconlon/pgc.pdf\#page=11}{question of Conlon, Lee and Versteegen}. We give a finite certificate for the four by four grid and a doubling argument that propagates non-positivity. A vertex is a cell, and each row and each column is a hyperedge.

\begin{theorem}
The $4$-uniform grid $G_4$ on $16$ vertices is non-positive and fails Sidorenko's inequality.
\end{theorem}

\begin{proof}
Take four colours $0,1,2,3$, identified with the elements of $\mathbb F_2^2$ by their binary digits. Write $\oplus$ for addition in this group. We will use the signed function $T$ on $\{0,1,2\}^4$ given by the table, with all unlisted values zero.
\[
\begin{array}{c|rrrrrr}
x&0000&0102&0201&0222&1001&1020\\ \hline
T(x)&-4&4&-4&6&-6&-4
\end{array}
\qquad
\begin{array}{c|rrrrr}
x&1122&1221&2012&2110&2211\\ \hline
T(x)&4&4&5&4&-6
\end{array}
\]
The table was found by numerical optimization. Its verification below uses only integer arithmetic.

Give each cell independently a uniform colour $c$, a uniform symbol in $\{0,1,2\}$ and, for each other colour $d$, an independent uniform label in $\{1,\ldots,q\}$ indexed by $d$. These data are mutually independent. Define a symmetric function $g$ on four labelled cells. Its value is zero unless the colours are distinct and, for every pair $c,d$, the label indexed by $d$ at the cell of colour $c$ equals the label indexed by $c$ at the cell of colour $d$. When these tests pass, take the value of $T$ on the four symbols in order of colour.

The surviving colourings are Latin squares. For each pair $c,d$, the cells of these colours form two disjoint perfect matchings between the four rows and the four columns. Their union consists of either one cycle of length eight or two cycles of length four. If there are $b_{cd}$ cycles, the probability that all label tests for this pair pass is $q^{b_{cd}-8}$. Indeed, the eight independent labels must be constant on each cycle. Tests for distinct colour pairs use disjoint random variables. Consequently, after multiplication by $q^{36}$ and passage to the limit $q\to\infty$, only Latin squares with $b_{cd}=2$ for all six pairs contribute.

Every such square reduces, by permuting rows and columns alone, to the square with colour $i\oplus j$ at cell $(i,j)$. To see this, first make the matching of colour zero the identity. Each other matching is then a fixed-point-free involution, so the three matchings are the three double transpositions. Give one row index zero and identify the three other indices by the colours of the corresponding neighbours of zero. Each matching of colour $c$ now acts by translation by $c$. In particular, there exists a square attaining all six maxima.

For this square let $x_{ic}$ denote the symbol in row $i$ at colour $c$. The product of the row and column weights has expectation $3^{-16}S$, where
\[
 S=\sum_{x\in\{0,1,2\}^{4\times4}}
 \prod_{i=0}^3 T((x_{ic})_{c=0}^3)
 \prod_{j=0}^3 T((x_{j\oplus c,c})_{c=0}^3)
 =-31999.
\]
Here is a short reproducible check of the last equality in Python. The row restriction leaves $11^4$ choices.
\begingroup\small\begin{verbatim}
from itertools import product
from math import prod
T = dict(zip("0000 0102 0201 0222 1001 1020 1122 1221 2012 2110 2211".split(),
             [-4, 4, -4, 6, -6, -4, 4, 4, 5, 4, -6]))
S = 0
for x in product(T, repeat=4):
    columns = [''.join(x[j ^ c][c] for c in range(4)) for j in range(4)]
    S += prod(T[row] for row in x) * prod(T.get(y, 0) for y in columns)
assert S == -31999
\end{verbatim}
\endgroup
The scaled limit of $t(G_4,g)$ is therefore a positive multiple of $S$. This gives a negative density for all sufficiently large $q$. The grid is connected, linear and $2$-regular. Hence it fails Sidorenko's inequality by \href{https://www.its.caltech.edu/~dconlon/pgc.pdf\#page=7}{Conlon, Lee and Versteegen, Theorem~3.6}.
\end{proof}

\section{A doubling argument}

\begin{lemma}\label{lem:nonpositive-grid-lift}
If $G_d$ is non-positive, then $G_{2d}$ is non-positive.
\end{lemma}

\begin{proof}
The idea is to force a two by two array of smaller grids and give the blocks different roles. Simply repeating the same signed witness on two disjoint grids would square its density.

For two bounded symmetric functions $h_0,h_1$ of $d$ variables, define a function $H$ on $2d$ bits, one bit $i_L$ per line $L$ of a $d$ by $d$ grid (a line is a row or column), by
\[
 H((i_L)_L)=\mathbb E\prod_{L} h_{i_L}((X_v)_{v\in L}),
\]
with independent samples on the cells. We claim we can realize any finite real linear combination of functions of the form $\prod_L u_{i_L}$, where $u=(u_0,u_1)$ is any real vector.

For a single term of coefficient $c\ne0$, take a bounded symmetric function $f$ with grid density of the same sign as $c$, using the constant one for a positive coefficient and the assumed witness for a negative coefficient. For several terms form a disjoint union of their probability spaces, giving the space for each term some positive mass $w$ with the masses summing to one. On tuples entirely in that space set
\[
 h_i=\left(\frac{|c|}{w^{d^2}|t(G_d,f)|}\right)^{1/(2d)}u_i f
 \qquad (i=0,1).
\]
Set both functions to zero on mixed tuples. Every nonzero contribution has all cells in the same space, since each row meets every column. The factors $w^{d^2}$ from sampling and $t(G_d,f)$ from the product now give exactly the desired coefficient, proving the claim.

Use this claim twice to obtain functions $h_0,h_1$ and $g_0,g_1$ whose corresponding functions on line bits are
\[
 H=\mathbf 1_{\text{all zero}}-\mathbf 1_{\text{all one}},
 \qquad
 J=1-\mathbf 1_{\text{all zero}}-\mathbf 1_{\text{all one}},
\]
respectively. The vectors $(1,0),(0,1),(1,1)$ suffice.

Independently at each cell of the $2d$ by $2d$ grid take a fair mark (black or white), a uniform label from $\{1,\ldots,q\}$, and independent samples from the two spaces for $h$ and $g$. A line has weight zero unless it has exactly $d$ black cells and their labels all agree. When the tests pass its weight is
\[
 h_0(X_{\rm black})g_0(Y_{\rm white})
 +h_1(X_{\rm black})g_1(Y_{\rm white}),
\]
where $X_{\rm black}$ denotes the $d$ samples for $h$ in the black cells and $Y_{\rm white}$ denotes the $d$ samples for $g$ in the white cells. This is a bounded symmetric kernel on $2d$ arguments.

The black cells must form a $d$-regular bipartite graph between rows and columns. If it has $b$ connected components, the probability of passing all label tests is $q^{b-2d^2}$. Each component has at least $d$ rows and $d$ columns, so $b\le2$. Equality holds precisely when the black cells form two disjoint $d$ by $d$ blocks. Such patterns exist and the white cells then form the two complementary blocks.

Fix a pattern with two black blocks, and condition on the label tests passing. Expand the weight on each line by choosing a bit. For fixed line bits, independence across blocks gives a factor $H$ on each black block and a factor $J$ on each white block. The two black blocks must each have constant line bits. Each white block uses rows from one black block and columns from the other, so the two constants must be distinct. There are exactly two such choices of line bits. Both have product $-1$, giving a conditional expectation of $-2$.

After multiplying the density by $q^{2d^2-2}$ and letting $q$ tend to infinity, the patterns with fewer components vanish. The limit is strictly negative, proving the lemma.
\end{proof}

\begin{theorem}
For every $r\ge3$, the grid $G_r$ is non-positive and fails Sidorenko's inequality.
\end{theorem}
\begin{proof}
For odd $r\ge3$, non-positivity is \href{https://arxiv.org/abs/2110.05349}{Sidorenko's Proposition~1.5}. Every other $r\ge3$ can be obtained by doubling either an odd integer at least three or the integer four, possibly repeatedly. The four-by-four result above and Lemma~\ref{lem:nonpositive-grid-lift} give the conclusion on signs. As before, \href{https://www.its.caltech.edu/~dconlon/pgc.pdf\#page=7}{Conlon, Lee and Versteegen, Theorem~3.6} gives failure of Sidorenko's inequality.
\end{proof}

\begin{corollary}
Every grid $G_r$ for $r\ge3$ is uncommon.
\end{corollary}
\begin{proof}
Take a signed witness $g$ with $|g|\le1$. Give each host vertex an independent sample from its probability space and an independent fair sign $\xi$. Given these labels, colour each edge red independently with probability $1/2+g(X_e)\prod_{v\in e}\xi_v/2$ and blue otherwise. In the product for a fixed injective grid, a term survives the sign average only if it chooses both or neither of the lines at every cell. Connectivity forces the empty or full choice. Since there are $2r$ lines, summing over red and blue gives monochromatic probability
$2^{1-2r}(1+t(G_r,g))<2^{1-2r}$.
The result follows by averaging. For odd $r$ this was already known, as discussed by Conlon, Lee and Versteegen in their introduction.
\end{proof}

\section{A conditional extension of the positive graph theorem}
\label{sec:reduction}
\textbf{Attribution and logical status.}
The \href{https://dimag.ibs.re.kr/tag/joonkyunglee/}{IBS DIMAG announcement} reports that Joonkyung Lee presented a proof of the positive graph conjecture on 17 November 2026, joint with David Conlon. We take the announced theorem as a hypothesis in this section. We have not examined a manuscript of their proof. Possible overlap with extensions in their work should be checked before any claim of priority.

The graph statement says that if $t(G,W)\ge0$ for every bounded real symmetric kernel $W$, then $G$ is obtained from two copies of one graph by identifying an independent set pointwise. Equivalently, it has an automorphism of order dividing two with fixed set $V_0$ independent and with the rest split into two exchanged sets $V_+,V_-$ with no edge between them. We call this a stable involution.

\subsection*{The uniform statement in a few lines}
\begin{corollary}[Assuming the announced graph theorem]\label{cor:nextsid}
\href{https://arxiv.org/pdf/2110.05349\#page=6}{Sidorenko's Conjecture 3.1} holds in all uniformities. A simple $r$-uniform hypergraph is positive precisely when it has a stable involution, meaning that no edge is contained in the fixed set or meets both exchanged sets.
\end{corollary}
\begin{proof}
The reverse direction follows by conditioning on the variables on the fixed set. For the forward direction assume $r\ge2$ and ignore isolated vertices. Make the incidence graph, adding private leaves to each edge node until it has the same odd degree $D$ larger than $r$ and all original vertex degrees. For each symmetric kernel $W$, integrate the variables at one edge node and its private leaves. The result is a bounded symmetric $r$-kernel applied to the original variables. Thus positivity of the hypergraph implies positivity of this ordinary graph.

Apply the announced theorem. The edge nodes are recognized by degree and none is fixed, since all neighbours of any fixed vertex are paired. Original vertices of degree at least two are recognized as well. At each exchanged pair of edge nodes, pair up the original degree-one neighbours with each other, and likewise the dummy leaves. Their numbers agree because the other neighbours already correspond. Removing the dummy leaves and reading off the original vertices gives the required involution. Every hyperedge stays in the half containing its edge node, together with possible fixed vertices. An edge consisting entirely of fixed vertices would be exchanged with an identical edge, impossible for a simple hypergraph.
\end{proof}
Sidorenko already explained the odd-uniform implication through the Levi graph. Padding removes the parity obstruction. The following form also removes the need for a common arity and full symmetry.

\subsection*{A formulation allowing prescribed permutations}

There are finitely many variables, and each occurrence of a factor consists of a symbol $a$ and a list of $r_a\ge1$ distinct variables, in order. Repetitions of entire factors are allowed. For each symbol prescribe any subgroup $\Gamma_a\le S_{r_a}$. The same bounded measurable real function $f_a$ is used at every occurrence of $a$, invariant under the permutations in $\Gamma_a$. The different symbols are independent choices. Say that the system is positive when
\[
 \int\prod_{e}f_{a(e)}(x_{e,1},\ldots,x_{e,r_{a(e)}})\,d\mathbf x\ge0
\]
for every choice of functions, with independent uniform variables on $[0,1]$.

\begin{theorem}[Reduction to the announced graph theorem]\label{thm:nextports}
Assuming the graph theorem, positivity is equivalent to the following decomposition. An involution of the variables fixes a set $V_0$ and exchanges $V_+$ and $V_-$. The occurrences are paired. One member of each pair uses only $V_0\cup V_+$, and its partner is obtained by applying the involution to its list and permuting the arguments by an element of $\Gamma_a$, with the same symbol.
\end{theorem}

This includes directed graphs, several edge colours, and cyclic rather than full symmetry. For repeated factors even a pair using only fixed variables is permitted. In every case the decomposition gives an integral of a square, conditional on the fixed variables.

\begin{proof}
For necessity, make a simple graph on the original variable vertices and auxiliary vertices, one separate construction for each occurrence. Omit unused variables. For an occurrence of symbol $a$ write $r=r_a$ and $\Gamma=\Gamma_a$. Use the following vertices.
\begin{itemize}
\item A centre $c$ has neighbours $p_1,\dots,p_r$ and $b_\gamma$ for all $\gamma\in\Gamma$. Connect $p_i$ to the $i$th original variable of this occurrence.
\item For each $\gamma$ and each $i$, introduce a new vertex $z_{\gamma,i}$ adjacent to $b_\gamma$ and to $p_{\gamma(i)}$.
\item By attaching private leaves, prescribe different degrees for the roles $c,p,b,z_1,\ldots,z_r$, also using different degrees for different symbols. Here $z_{\gamma,i}$ has role $z_i$. Take all prescribed degrees above every unpadded degree in the graph, taking the centre degrees odd.
\end{itemize}
For each $\pi\in\Gamma$, permuting the $p$'s by $\pi$ and sending $b_\gamma$ and $z_{\gamma,i}$ to $b_{\pi\gamma}$ and $z_{\pi\gamma,i}$, respectively, preserves the construction after permuting the boundary accordingly. Conversely an isomorphism between occurrences respecting the roles must induce a permutation $\pi$ in $\Gamma$ on the $p$'s. Indeed the image of $b_{\rm id}$ is some $b_\gamma$, and the $r$ distinct roles at its neighbours force $\pi(i)=\gamma(i)$ for every $i$.

Integrating all auxiliary variables of this occurrence against any fixed graph kernel gives a function with the required invariance. Different occurrences have disjoint auxiliary variables, so positivity of the system gives a positive graph. Apply the graph theorem. Vertices with prescribed roles are recognized by their degrees. The original variables of degree at least two must map to original variables, since all other unprescribed vertices are leaves. At a $p$ joined to an original leaf, that leaf might be exchanged with a padding leaf. Repair this by pairing the original leaves across the corresponding $p$'s, and pairing padding leaves separately. This is possible because each $p$ has exactly one original neighbour and the original neighbours of higher degree have been recognized.

No centre is fixed. Every $p$ or $b$ has a unique centre neighbour and therefore cannot be fixed either. Each $z$ has a unique $b$ neighbour, so is also moved. All these vertices for one occurrence are connected, hence belong to the same exchanged side. In particular the leaf repair just described preserves the side condition. Thus the centres pair the occurrences, all their original neighbours are on the appropriate side or fixed, and the permutation on each list belongs to the prescribed subgroup. This proves necessity.
\end{proof}

The ordinary graph theorem is itself a special case, with one binary symbol and full symmetry. The reduction therefore gives an equivalence.

\clearpage
\phantomsection

\end{document}